\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=26mm,top=28mm,bottom=27mm,headheight=23pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{142A41}
\definecolor{sea}{HTML}{006662}
\definecolor{muted}{HTML}{465F73}
\definecolor{rulegray}{HTML}{AEC5C7}
\usepackage[unicode,pdfencoding=auto,colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea]{hyperref}
\hypersetup{pdfauthor={justin},pdftitle={Sharp Dimension Bounds and Multiplicity Spectra for Tate Module Realizations with an Application to Algorithmic Shafarevich},pdfsubject={Arithmetic geometry and Galois representations}}
\fancypagestyle{body}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\color{muted}Tate module realizations and algorithmic Shafarevich}
\fancyhead[R]{\footnotesize\sffamily\color{sea}justin}
\fancyfoot[C]{\small\sffamily\color{muted}\thepage}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height 0.42pt\hfill}}}
\newtheoremstyle{result}{7pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\Ql}{\Q_\ell}
\newcommand{\Qb}{\overline{\mathbf Q}_\ell}
\newcommand{\Gal}{G_K}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Fr}{\operatorname{Frob}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\mul}{k_{\min}}
\newcommand{\arx}[2]{\href{https://arxiv.org/abs/#1}{\emph{#2}}}
\newcommand{\glnlink}[2]{\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Challenge.lean\#L#1}{#2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\bfseries\color{ink}\LARGE
Sharp Dimension Bounds and Multiplicity Spectra\\[4pt]
for Tate Module Realizations with an Application\\[4pt]
to Algorithmic Shafarevich\par}
\vspace{10pt}
{\large justin\par}
\vspace{4pt}
{\small\color{muted}30 December 2026\par}
\end{center}
\vspace{3pt}
\begin{abstract}
Let $V$ be a semisimple $\mathbf Q_\ell$-representation of the absolute Galois group of a number field, of dimension $2g$ and with rational Frobenius traces outside a finite set. Suppose that each absolute constituent occurs in the Tate module of an abelian variety over the same field. We determine the least dimension of a single abelian variety supplying all distinct constituents and the least $k$ for which $V^{\oplus k}$ is an entire rational Tate module. As the field, prime and representation vary, the first minimum has sharp maximum $g\max\{2,g\}$. The second takes exactly the positive integers $k$ for which the sum of the exact prime powers dividing $k$, decreased by one when $k\equiv 2\pmod{4}$, is at most $g$. The correction comes from quaternionic multiplication. Assuming a weight-one case of Fontaine--Mazur, we use these results to prove termination of a variant of the Alp\"oge--Lawrence algorithm for Shafarevich's problem. The algorithm uses one finite Frobenius test set and a dimension bound on its auxiliary abelian varieties.
\end{abstract}

\section{Two realization problems}
Let $K$ be a number field and let $\Gal=\operatorname{Gal}(\overline K/K)$.
Write $V_\ell A=T_\ell A\otimes_{\Z_\ell}\Ql$ for the covariant rational
Tate module of an abelian variety $A/K$. Throughout the paper, simplicity,
isogenies and endomorphisms are over $K$ unless otherwise specified.

Fix $g\ge1$. Consider a continuous semisimple $\Ql$-representation $V$
of $\Gal$ of dimension $n=2g$, subject to the following two conditions.
\begin{enumerate}
\item[(R)] At all but finitely many finite places $v$ of $K$, the representation
is unramified and $\tr V(\Fr_v)\in\Q$. We use arithmetic Frobenius.
\item[(A)] For every irreducible constituent $W$ of
$V_{\Qb}:=V\otimes_{\Ql}\Qb$ there exists an abelian variety $A_W/K$
such that $W$ occurs in $V_\ell A_W\otimes_{\Ql}\Qb$.
\end{enumerate}
The field of definition in (A) matters. Two distinct simple isogeny
classes over $K$ cannot supply the same absolute constituent. Indeed, an
overlap gives a nonzero equivariant homomorphism after extending the
coefficient field, and hence a nonzero $K$-homomorphism by Faltings
\cite{Fal}. This observation lets us measure two different costs of realization.

Let $b(V)$ be the least dimension of an abelian variety $B/K$ such that
every distinct irreducible constituent of $V_{\Qb}$ occurs at least once in
$V_\ell B\otimes\Qb$. Multiplicities in $V$ are ignored in this definition.
Let $\mul(V)$ be the least positive integer $k$ for which
\[
                 V^{\oplus k}\simeq V_\ell B
       \quad\text{as $\Ql[\Gal]$-modules for some $B/K$.}
\]
We prove below that this second minimum exists. An abelian surface with
quaternionic multiplication illustrates the distinction. At a split prime
its Tate module can be the sum of two copies of a two-dimensional
representation, although no elliptic curve supplies even one copy.

\begin{theorem}[Sharp dimension bound]\label{thm:dim}
For representations satisfying \textup{(R)} and \textup{(A)},
\[
                         b(V)\le g\max\{2,g\}.
\]
For each $g$ equality is attained for some $K,\ell,V$.
\end{theorem}

For a positive integer $k$ define
\[
 c(k)=\sum_{p^a\parallel k}p^a-\mathbf 1_{\{v_2(k)=1\}},
 \qquad c(1)=0 ,
\]
where the sum runs over primes $p\mid k$, once for each prime, with
$a=v_p(k)$. In particular $c(2)=1$, $c(4)=4$ and $c(6)=4$.
\begin{theorem}[Multiplicity spectrum]\label{thm:spectrum}
As $K,\ell,V$ vary subject to \textup{(R)}, \textup{(A)} and
$\dim V=2g$, the set of values of $\mul(V)$ is
\[
                   \{k\ge1:c(k)\le g\}.
\]
\end{theorem}
The unmodified sum of exact prime powers occurs in the description
of the possible orders of permutations on $g$ letters, and hence in
Landau's function \cite[(1.1)]{DN}. The correction here comes from an
index-two division algebra with center $\Q$. A single unit of $g$ suffices
for a factor of two in $\mul(V)$, whereas a factor of four costs at least
four units.

\paragraph{Relation to earlier work.}
Patrikis, Voloch and Zarhin \cite[\S4]{PVZ} exhibit obstructions to global
realization by abelian varieties, including examples with quaternionic
multiplication. The dimension identity and Schur-index divisibility we
use also occur in Fit\'e, Florit and Guitart \cite[proof of Proposition 2.2,
especially (2.2)]{FFG}. Huang \cite[Lemma 4.2]{Huang} gives a related
rational compression argument for Hodge structures, retaining the Schur
index and counting each auxiliary variety once. Our questions concern
the minimum over $K$-varieties for a given arithmetic representation
and the exact range of both minima at fixed rank.

Alp\"oge and Lawrence \cite{AL} give a conditional algorithm for
Shafarevich's problem. We adapt their two searches using a bound on
the distinct simple factors, a full Weil polynomial test and a fixed
Frobenius comparison set. The only conjectural representation-theoretic
input to this adaptation is stated in Section~\ref{sec:algorithm}.
Theorems~\ref{thm:dim} and~\ref{thm:spectrum} do not require that input.
Our application concerns termination. For a different approach to explicit
height and counting bounds see Goel \cite{Goel}.

\section{Simple factors and rational Frobenius traces}\label{sec:descent}
Choose pairwise nonisogenous simple $A_i/K$, $1\le i\le t$, supplying
the constituents of $V_{\Qb}$. This is possible by (A) and Poincar\'e
complete reducibility. Omit every unused factor. Set
\[
 D_i=\End_K(A_i)\otimes\Q,\quad E_i=Z(D_i),\quad
 e_i=[E_i:\Q],\quad d_i^2=[D_i:E_i].
\]
Here $Z(D_i)$ denotes the center. Each $D_i$ is a division algebra.

\begin{lemma}\label{lem:simple}
There are pairwise nonisomorphic absolutely irreducible representations
$W_{i,\tau}$ indexed by $i$ and the embeddings $\tau:E_i\hookrightarrow\Qb$
such that
\begin{equation}\label{eq:blocks}
 V_\ell A_i\otimes\Qb\simeq
 \bigoplus_{\tau:E_i\hookrightarrow\Qb} W_{i,\tau}^{\oplus d_i}.
\end{equation}
Writing $s_i=\dim W_{i,\tau}$, independently of $\tau$, we have
\begin{equation}\label{eq:size}
           d_i\mid s_i,\qquad 2\dim A_i=e_i d_i s_i .
\end{equation}
\end{lemma}
\begin{proof}
By Faltings's semisimplicity and homomorphism theorems \cite{Fal},
the commutant after extension of scalars is
$D_i\otimes_\Q\Qb\simeq\prod_\tau M_{d_i}(\Qb)$.
Formation of the commutant commutes with scalar extension since the
linear equations defining it are spanned by finitely many equations.
The matrix blocks give \eqref{eq:blocks}. Disjointness across $i$
follows from $\Hom_K(A_i,A_j)=0$ for $i\ne j$.

Fix an embedding $K\hookrightarrow\C$. The space $H_1(A_i(\C),\Q)$
is a free left $D_i$-module of some rank $h_i$. Betti--\'etale comparison
respects the endomorphisms. Each central block after scalar extension
has dimension $h_i d_i^2$, so $s_i=h_i d_i$. This gives \eqref{eq:size}.
\end{proof}

\begin{lemma}[Descent of multiplicities]\label{lem:mult}
For fixed $i$, the multiplicity of $W_{i,\tau}$ in $V_{\Qb}$ is independent
of $\tau$. Denote it by $m_i$. Then $m_i>0$ and
\begin{equation}\label{eq:trace}
 \sum_i e_i s_i m_i=2g,\qquad
 \tr V(\sigma)=\sum_i\frac{m_i}{d_i}\tr V_\ell A_i(\sigma)
 \quad(\sigma\in\Gal).
\end{equation}
\end{lemma}
\begin{proof}
Take a common good place $v\nmid\ell$ away from the exceptional set in (R).
For $a\in E_i$ the trace of $a\Fr_v$ on $V_\ell A_i$ belongs to $\Q$.
Indeed, at good reduction we can specialize $a$ and compose it with
the Frobenius endomorphism of the special fiber. Clear denominators
and use the integral characteristic polynomial of an endomorphism
\cite[Theorem 10.9 and Proposition 10.20]{Milne}.

By nondegeneracy of the field trace pairing there exists $b_{iv}\in E_i$
such that this linear functional in $a$ equals
$\operatorname{Tr}_{E_i/\Q}(ab_{iv})$. Comparing the coefficients of the
distinct embeddings of $E_i$ in \eqref{eq:blocks} gives
\[
          \tr W_{i,\tau}(\Fr_v)=\tau(b_{iv}/d_i).
\]
Let $m_{i,\tau}$ be the initial multiplicities, allowing zeros. The sum
$\sum_{i,\tau}m_{i,\tau}\tau(b_{iv}/d_i)$ belongs to $\Q$. Apply any
automorphism over $\Q$ of the algebraic closure of $\Q$ inside $\Qb$.
The resulting permutation of embeddings preserves the total trace at
every such $v$. Thus the direct sum obtained by permuting multiplicities
of the original continuous representations has the same trace on a
dense union of conjugacy classes by Chebotarev. Continuity and
Brauer--Nesbitt give equality of multiplicities. Transitivity on the
embeddings for each $i$ proves the assertion. Only algebraic trace values
were conjugated. Positivity follows from the choice of factors, and
\eqref{eq:trace} follows from the decomposition.
\end{proof}

\begin{prop}[The two minima for a given representation]\label{prop:min}
With the preceding notation,
\begin{equation}\label{eq:min}
 b(V)=\sum_i\dim A_i=\frac12\sum_i e_i d_i s_i,\qquad
 \mul(V)=\lcm_{1\le i\le t}\left(\frac{d_i}{\gcd(d_i,m_i)}\right).
\end{equation}
If $V$ is unramified at a finite place $v\nmid\ell$, all the $A_i$ have
good reduction at $v$.
\end{prop}
\begin{proof}
A variety supplying the distinct constituents must have each $A_i$ as
an isogeny factor by the disjointness in Lemma~\ref{lem:simple}. Their
product suffices. A variety realizing $V^{\oplus k}$ must have precisely
these simple factors, and the exponent of $A_i$ in its isogeny decomposition
must equal $km_i/d_i$. Conversely, if all these exponents are integers,
the product with these exponents realizes $V^{\oplus k}$ by
\eqref{eq:trace} and the semisimple character criterion over $\Ql$.
This proves both formulas. Finally every absolute constituent of each
$V_\ell A_i$ occurs in $V_{\Qb}$ by Lemma~\ref{lem:mult}. Thus inertia at
$v$ acts trivially on $V_\ell A_i$, and N\'eron--Ogg--Shafarevich applies.
\end{proof}

\section{Upper bounds}\label{sec:upper}
Choose a $K$-polarization on each $A_i$. Its Rosati involution restricts
to a positive involution on $D_i$. By Albert's classification
\cite[\S1]{Totaro}, if $d_i>2$ the center is a CM field. In particular
$e_i\ge2$, and \eqref{eq:size} and \eqref{eq:trace} give
\[
         d_i\le s_i\le 2g/e_i\le g .
\]
The remaining division algebras have $d_i\le2$. Therefore
\[
       2b(V)\le \max\{2,g\}\sum_i e_i s_i\le 2g\max\{2,g\}.
\]
This proves the inequality in Theorem~\ref{thm:dim}.

To prove necessity in Theorem~\ref{thm:spectrum}, put
$u_i=d_i/\gcd(d_i,m_i)$. The function $c$ is subadditive under least
common multiples. Indeed, for each prime one takes the larger of the two
exponents, and the cost of that exponent is at most the sum of the two
costs. Also $c(u)\le u$ for every positive integer $u$, since for $u>1$
the sum of the distinct exact prime powers is at most their product.
If $d_i>2$, then
\[
            c(u_i)\le d_i\le e_i s_i m_i/2 .
\]
If $d_i=2$, then $c(u_i)\le1$ while $s_i\ge2$. If $d_i=1$, the cost
is zero. Summing and using \eqref{eq:min} proves $c(\mul(V))\le g$.

\section{Construction of extremal examples}\label{sec:examples}
For the converse statements we need simple abelian varieties whose
endomorphism algebras have large Schur index relative to their dimension.

\begin{lemma}\label{lem:blocks}
For each $d\ge3$ there exists an absolutely simple abelian variety
of dimension $d^2$ over a number field whose geometric endomorphism
algebra is a central division algebra of degree $d$ over an imaginary
quadratic field. For $d=2$ there are infinitely many pairwise
geometrically nonisogenous absolutely simple abelian surfaces over
number fields with indefinite quaternionic multiplication over $\Q$.
In each case the base field may be chosen to define all endomorphisms.
\end{lemma}
\begin{proof}
Let $d\ge3$. Take an imaginary quadratic field $E$ and a rational
prime split in $E$. Prescribe the invariants $1/d$ and $-1/d$ at the
two places over this prime, and zero at every other place. The global
Brauer invariant sequence and the equality of period and index for
number fields give a division algebra $D/E$ of degree $d$. The
corestriction to $\Q$ vanishes, by summing the invariants over each
place \cite[\S\S2--3]{Kl}. By the Albert--Riehm--Scharlau theorem
\cite[Theorem 3.1(2)]{KMRT}, $D$ has an involution $*$ of the second kind.

We recall why this involution can be made positive. Identify
$D\otimes_\Q\mathbf R$ with $M_d(\C)$. The involution is adjoint to
a nonsingular Hermitian matrix $H$, so $x^*=H^{-1}\overline{x}^{\,t}H$.
Its fixed subspace is defined over $\Q$, and its rational points are dense
in the real fixed subspace. The matrix $H^{-1}$ lies in the latter.
Choose a rational fixed element $a$ sufficiently close to $H^{-1}$
that $Ha$ is positive definite. Then $x\mapsto a^{-1}x^*a$ is positive.

Use the weight-one case of Totaro's description of the Shimura
classification \cite[Theorem 3.1]{Totaro}. In its notation take
$L=D$, $m=1$, $q=d$, $F_0=E$, $F=\Q$ and $(r_1,s_1)=(1,d-1)$.
Here $2d^2=[D:\Q]$ and $r_1+s_1=mq$. The signature has both entries
positive, excluding case (c). Cases (d) and (e) require $q=1$ and
$q=2$, respectively. The resulting simple polarizable weight-one
rational Hodge structure gives a complex abelian variety of dimension
$d^2$ with endomorphism algebra $D$ up to passage to the opposite
algebra, which leaves the invariants needed here unchanged.

For $d=2$ take a type II indefinite quaternion division algebra over
$\Q$ with positive involution. The same classification in dimension
two gives a simple abelian surface with that endomorphism algebra.
Varying the nonempty even set of finite ramified primes gives pairwise
nonisomorphic algebras, hence nonisogenous surfaces. The type IV
choice with $d=2$ and signature $(1,1)$ would instead meet exception (e).

Finally, the specialization theorem of Hulek--Laface
\cite[Theorem 8.1, proof due to Moonen]{HL} realizes the same dimension
and geometric endomorphism algebra with involution over a number field.
The algebra is a division algebra, so the variety is absolutely simple.
A finite extension defines all geometric endomorphisms.
\end{proof}

\begin{lemma}\label{lem:root}
For any finite collection of the varieties from Lemma~\ref{lem:blocks},
we can take one number field $K$ and one odd prime $\ell$, unramified
in $K$, such that for each variety $A$ of index $d$ in the collection
\[
              V_\ell A\simeq U^{\oplus d}
\]
over $\Ql$ for a representation $U$ satisfying \textup{(R)} and \textup{(A)}.
Its rank is $2d$ for $d\ge3$ and two for $d=2$. Moreover $b(U)=\dim A$
and $\mul(U)=d$.
\end{lemma}
\begin{proof}
Take the compositum of fields of definition of the varieties and all
their endomorphisms. Choose $\ell$ unramified there, split in all the
centers and outside the finitely many primes of bad reduction, ramification
of the division algebras and nonmaximality of the endomorphism orders.
Such primes exist by Chebotarev. In each matrix factor of
$\End_K(A)\otimes\Z_\ell$ take a primitive diagonal idempotent.
Their sum projects onto a $\Ql$-representation $U$ with one copy of
each $W_{i,\tau}$ attached to $A$. The diagonal matrix units yield
$d$ isomorphic summands. The trace of $U$ is $1/d$ times the trace for
$A$, so (R) holds. Property (A) is immediate, and
Proposition~\ref{prop:min} proves the assertions about the minima.

In fact the arithmetic Frobenius polynomials of $U$ at good places away
from $\ell$ are integral Weil polynomials. Their $d$th powers are those
of $A$. The monic $d$th root, when it exists, has rational coefficients
by comparing coefficients successively, and its roots are algebraic
integers. At places over $\ell$, the integral projector acts on the
$\ell$-divisible group of the good model and cuts out a direct summand.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:dim}]
For $g\ge3$, take $d=g$ in Lemma~\ref{lem:root}. This gives a single
source of dimension $g^2$. For $g=1,2$, take the direct sum of the
representations from $g$ pairwise nonisogenous quaternionic surfaces.
The minimum dimension is then $2g$. Together with Section~\ref{sec:upper}
this proves sharpness.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:spectrum}]
For each exact prime power $p^a\parallel k$ choose a block of index
$d=p^a$ as in Lemma~\ref{lem:root}, using a quaternionic surface when
$d=2$. The blocks for distinct prime powers here have distinct
dimensions as abelian varieties, and hence disjoint sets of absolute
constituents. Their combined rank is $2c(k)$. Add $g-c(k)$ copies
of the full Tate module of an elliptic curve over $K$, which contributes
no further divisibility condition. When $k=1$ only this last step is
needed. Formula \eqref{eq:min} gives the least common multiple of the
chosen prime powers, namely $k$.
\end{proof}

\begin{example}
For $g=4$ the multiplicity spectrum is $\{1,2,3,4,6\}$.
The direct sum from a quaternionic surface and a type IV ninefold
has rank eight, $b(V)=11$ and $\mul(V)=6$. The maximum of $b(V)$ at
this rank is sixteen, attained by the degree-four construction.
The two maxima occur on different representations.
\end{example}

\section{A fixed finite comparison set}\label{sec:comparison}
Fix $\ell$ and let $S'$ be a finite set of finite places of $K$ containing
all places above $\ell$. For an integer $n=2g$, take a computable finite
set $T$ outside $S'$ whose Frobenius classes meet every conjugacy class
of every Galois extension of $K$ of degree at most $\ell^{2n^2}$ unramified
outside $S'$. Such a set can be found by effective Hermite--Minkowski,
followed by Chebotarev and a finite number of prime searches
\cite[Lemma 3.1]{Alp}, \cite[\S6]{AL}. This cutoff bounds the degrees of
extensions used to find $T$.

A list consists of pairwise nonisogenous simple $A_i/K$ of good reduction
outside $S'$ and integers $m_i\ge1$ with $\sum_i e_i s_i m_i=n$.
The notation is that of Section~\ref{sec:descent}. Its function is
\[
                   f(\sigma)=\sum_i (m_i/d_i)\tr V_\ell A_i(\sigma).
\]
There is no requirement that $d_i$ divide $m_i$.

\begin{lemma}[Finite comparison]\label{lem:test}
Two such functions agreeing on $T$ agree on $\Gal$. The same holds if
one is replaced by the trace of a continuous rank-$n$ representation
over $\Ql$ unramified outside $S'$.
\end{lemma}
\begin{proof}
We give a reduction to Alp\"oge's version of Faltings's lemma
\cite[Lemma 3.1]{Alp}. Take the totally ramified extension
$L=\Ql(\sqrt[n!]{\ell})$, which is the completion of a number field
and still has residue field $\F_\ell$. For each place $\lambda\mid\ell$
of $E_i$ and each field factor $M$ of $E_{i,\lambda}\otimes_{\Ql}L$,
\[
             [M:E_{i,\lambda}]\,[E_{i,\lambda}:\Ql]=[M:L]\,n!.
\]
As $d_i[E_{i,\lambda}:\Ql]\le d_i e_i\le n$, the product
$d_i[E_{i,\lambda}:\Ql]$ divides $n!$. Thus $d_i$ divides $[M:E_{i,\lambda}]$.
Restriction multiplies the local Brauer invariant by this degree
\cite[\S2]{Kl}, so $D_i$ splits over every such $M$. Choose an idempotent
of matrix rank one in every simple factor of $D_i\otimes_\Q L$.
The resulting summand of $V_\ell A_i\otimes L$ has trace
$\tr V_\ell A_i/d_i$, as one sees after extension to $\Qb$.
Summing $m_i$ copies for each $i$ gives a rank-$n$ representation over $L$
with trace $f$. By compactness it admits a stable lattice. Now apply
\cite[Lemma 3.1]{Alp} with residue field bound $\ell$.
\end{proof}

One can also argue directly over $\Ql$ by the linear span method
of \cite{Fal,DR,AL}. On each list side take each $V_\ell A_i$ once.
By \eqref{eq:blocks} the dimension of the image algebra is at most
$\sum_i e_i s_i^2\le n^2$, since repeated isomorphic summands use identical
matrices in compatible bases. An ordinary rank-$n$ representation satisfies
the same bound. Choose stable lattices and take the simultaneous
$\Z_\ell$-span $R$ of the group image on the two sides. It is a finite
free algebra of rank at most $2n^2$. Its intrinsic $\ell$-adic topology
agrees with the induced topology, by compactness. The image in
$(R/\ell R)^\times$ is therefore a finite continuous quotient of order
at most $\ell^{2n^2}$. All conjugates of the selected Frobenius elements
together span $R/\ell R$ linearly, hence span $R$ by Nakayama.
The difference of the two functions is induced by a $\Ql$-valued linear
functional vanishing on these lifts. This argument never reduces the
rational coefficients $m_i/d_i$ modulo $\ell$.

\section{Conditional algorithmic Shafarevich}\label{sec:algorithm}
Now fix a finite set $S$ of finite places of $K$ and $g\ge1$.
Choose an odd prime $\ell$ unramified in $K$ with no place over $\ell$
in $S$. Set $S'=S\cup\{v:v\mid\ell\}$. For the next hypothesis we use
geometric Frobenius and the convention that the cyclotomic character has
Hodge--Tate weight $-1$.

\paragraph{Hypothesis W.}
Every absolutely irreducible continuous $\Qb$-representation of $\Gal$
of rank at most $2g$, defined over a finite extension of $\Ql$,
unramified outside $S'$, crystalline at all places over $\ell$,
pure of weight one and with all labelled Hodge--Tate weights in
$\{0,1\}$, occurs in $H^1_{\mathrm{\acute et}}(A_{\overline K},\Qb)$
for an abelian variety $A/K$. Here purity means that at almost all
places the geometric Frobenius eigenvalues are algebraic and all
their complex absolute values are $(Nv)^{1/2}$.

The implication used here is motivated by the weight-one statement
in the anonymous \texttt{constantterm/gln} project \cite{GLn}. We state W
explicitly as a hypothesis. The argument does not certify the formal
development or its comparison with the classical definitions.

\begin{theorem}\label{thm:algorithm}
Assume W for the chosen $K,S',\ell$ and $g$. There is a terminating
algorithm listing the $K$-isogeny classes of $g$-dimensional abelian
varieties over $K$ having good reduction outside $S$.
It uses a single comparison set as in Section~\ref{sec:comparison}.
For each auxiliary list the sum of the dimensions of its distinct simple
factors is at most $g\max\{2,g\}$. The unpolarized $K$-isomorphism classes
and the polarized $K$-isomorphism classes of any prescribed polarization
degree are also computable.
\end{theorem}

\begin{proof}
We modify Algorithm 3.1 of Alp\"oge--Lawrence \cite{AL}. We use their
effective procedures in Sections 5--7 and 11, independently of their
Conjecture 2.1. Set $n=2g$ and compute $T$ as above. For each integer
label $(a_v)_{v\in T}$ with $|a_v|\le n\sqrt{Nv}$, interleave the two
searches below. There are finitely many labels, and the Weil bound
includes every possible solution.

\paragraph{First search.}
At level $N\ge1$ enumerate the continuous representations
$\Gal\to\GL_n(\Z/\ell^N\Z)$ unramified outside $S'$, using
\cite[Lemma 6.1]{AL}. Require the indicated traces modulo $\ell^N$
at $T$. At every $\lambda\mid\ell$ require a finite flat model of the
torsion module over $\mathcal O_{K_\lambda}$, using
\cite[Lemma 6.4]{AL}. At the first $N$ places outside $S'$ in a fixed
effective ordering, require that the characteristic polynomial of
arithmetic Frobenius be the reduction modulo $\ell^N$ of a monic integral
polynomial of degree $n$ all of whose complex roots have absolute value
$\sqrt{Nv}$. At each place there are only finitely many possibilities,
since the coefficient of $X^{n-j}$ has absolute value at most
$\binom{n}{j}(Nv)^{j/2}$. The root condition is decidable by exact
algebraic number arithmetic.

Impose the tests also on every lower projection. Use actual matrix
representations, with edges given by reduction. This gives a finitely
branching tree. If a level is empty, discard the label. A genuine
solution, with a basis chosen on its integral Tate module, passes
every test.

\paragraph{Second search.}
Enumerate lists as in Section~\ref{sec:comparison}, subject to the
stated dimension bound, and test their functions at $T$ against the
label. One can enumerate projective descriptions of abelian varieties
with their group laws by increasing total encoding length. Conductor,
Frobenius traces and endomorphism rings are computable by
\cite[Theorems 7.2, 7.4 and 7.7]{AL}. Use the decomposition of the
rational endomorphism algebra \cite[Proposition 11.1]{AL} to test
simplicity and compute $e_i,d_i,s_i$. For two simple factors, the
off-diagonal Hom space in the endomorphism algebra of their product
detects isogeny. The multiplicities to be tried are at most $n$.

Once a list matches, any genuine solution with this label has the
same character on $\Gal$ by Lemma~\ref{lem:test}. Over $\Qb$ the
function of the list is the character of the sum of $m_i$ copies of
each $W_{i,\tau}$. Thus a solution would have exactly those absolute
multiplicities. If some $d_i\nmid m_i$, discard the label. Otherwise
form $B=\prod_i A_i^{m_i/d_i}$. Check good reduction outside $S$,
including the places over $\ell$. Retain its isogeny class if it passes,
and discard the label otherwise. These decisions are conclusive because
good reduction is isogeny invariant and the Tate module determines the
isogeny class. This reasoning does not require proving that the matched
list came from an infinite path.

\paragraph{Termination.}
If the first search never discards the label, K\"onig's lemma gives
a compatible path, hence a continuous integral representation on a free
$\Z_\ell$-module. At each fixed $v\notin S'$ the set of candidate Weil
polynomials is finite, and one of them agrees with the limiting
characteristic polynomial modulo arbitrarily high powers of $\ell$.
The two polynomials are therefore equal.

At each $\lambda\mid\ell$, all finite levels are finite flat. By
Raynaud's criterion \cite[p.~2, citing Raynaud 2.3.1]{Kisin}, the
lattice comes from an $\ell$-divisible group over the local integer
ring. Its rational representation is crystalline with Hodge--Tate
weights in $\{-1,0\}$. Put $V$ equal to the global rational
semisimplification. Crystalline representations are closed under
subquotients, and the labelled weights on a subquotient are among
the original ones. Each absolute constituent of $V^\vee$ is defined
over a finite coefficient extension. Geometric Frobenius on the dual
has the characteristic polynomial of arithmetic Frobenius on the
original representation, so these constituents satisfy W.

By W and duality, $V$ satisfies (A). The polynomial test gives (R).
Lemmas~\ref{lem:simple} and~\ref{lem:mult} and
Proposition~\ref{prop:min} give a matching list with all factors of good
reduction outside $S'$. Its total dimension is bounded by
Theorem~\ref{thm:dim}. Thus the second search must find a match.
No path needs to be computed. Every label terminates in one of the
searches.

\paragraph{Isomorphism classes.}
For each representative, the isogeny degree bound of
\cite[Theorems 7.12--7.13]{AL} reduces the search to quotients by
Galois-stable subgroups of bounded order. Use \cite[Theorem 7.11]{AL}
to remove duplicates. For specified polarization degree use the finite
list of possible polarization types and \cite[Theorems 7.8, 7.10 and
7.14]{AL}. This finishes the algorithm.
\end{proof}

\paragraph{Scope.}
The full polynomial test ensures purity. For instance, integral traces
and the two Hodge--Tate weights alone allow the covariant representation
$\mathbf 1\oplus\chi_\ell$, whose arithmetic Frobenius roots are $1$ and
$Nv$. The proof makes no assertion about all representations in
\cite[Conjecture 2.1]{AL}. The sharpness in Theorem~\ref{thm:dim}
concerns $b(V)$ for the specified class of representations. No lower
bound on the resources of other algorithms is implied, and the dimension
bound yields no a priori cutoff on the heights of equations or the depths
of the finite tests.

\paragraph{Preparation.}
At the contributor's direction, OpenAI Codex assisted with the literature
search and mathematical development and generated the manuscript.
The proofs are given in ordinary mathematical language. No formal
verification is claimed.


\begingroup
\small
\begin{thebibliography}{KMRT}
\raggedright\setlength{\itemsep}{4pt}
\bibitem[A]{Alp}
L.~Alp\"oge,
\arx{2109.07917v2}{Modularity and effective Mordell I},
arXiv:2109.07917v2 (2021).
\bibitem[AL]{AL}
L.~Alp\"oge and B.~Lawrence,
\arx{2408.11653v1}{Conditional algorithmic Mordell},
arXiv:2408.11653v1 (2024).
\bibitem[DR]{DR}
P.~Das and C.~S.~Rajan,
\arx{2012.15598}{Finiteness theorems for potentially equivalent Galois
representations: extension of Faltings' finiteness criteria},
arXiv:2012.15598.
\bibitem[DN]{DN}
M.~D\'el\'eglise and J.-L.~Nicolas,
\arx{1907.07664}{The Landau function and the Riemann Hypothesis},
arXiv:1907.07664 (2019).
\bibitem[F]{Fal}
G.~Faltings,
\href{https://doi.org/10.1007/BF01388432}{\emph{Endlichkeitss\"atze f\"ur
abelsche Variet\"aten \"uber Zahlk\"orpern}}, Invent. Math. \textbf{73}
(1983), 349--366. \href{https://doi.org/10.1007/BF01388572}{Erratum},
\textbf{75} (1984), 381.
\bibitem[FFG]{FFG}
F.~Fit\'e, E.~Florit and X.~Guitart,
\arx{2412.21183v3}{Abelian varieties genuinely of $\mathrm{GL}_n$-type},
arXiv:2412.21183v3 (2026).
\bibitem[G]{GLn}
Anonymous, \href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{\texttt{constantterm/gln}},
revision \texttt{9924a35}, \texttt{Challenge.lean},
\glnlink{33872-L33875}{lines 33872--33875},
\glnlink{33885}{33885} and \glnlink{37686-L37690}{37686--37690}.
\bibitem[Go]{Goel}
D.~Goel,
\href{https://hexagonmath.org/2612.01092v1}{\emph{Effective Shafarevich,
Isogeny, and Unfixed-Conductor Northcott Bounds for Abelian Varieties}},
Hexagon 2612.01092v1 (2026).
\bibitem[HL]{HL}
K.~Hulek and R.~Laface,
\arx{1703.05882v3}{On the Picard numbers of abelian varieties},
arXiv:1703.05882v3 (2017).
\bibitem[H]{Huang}
H.~Huang,
\href{https://hexagonmath.org/2612.06065v1}{\emph{Single-Exponential
Auxiliary Dimensions for Hodge and Tate Tensors of Abelian Varieties}},
Hexagon 2612.06065v1 (2026).
\bibitem[Ki]{Kisin}
M.~Kisin, \href{https://people.math.harvard.edu/~kisin/notes/notes5.pdf}{\emph{Lectures on Deformations of Galois Representations}},
Lecture 5, Flat deformations.
\bibitem[Kl]{Kl}
E.~Kleinert,
\href{https://webdoc.sub.gwdg.de/ebook/serien/e/hbm/hbm2007270.pdf}{\emph{On the Restriction and Corestriction of Algebras over Number Fields}},
Hamburger Beitr\"age zur Mathematik 270 (2007).
\bibitem[KMRT]{KMRT}
M.-A.~Knus, A.~Merkurjev, M.~Rost and J.-P.~Tignol,
\href{https://www.maths.ed.ac.uk/~aar/papers/involutions.pdf}{\emph{The Book of Involutions}},
American Mathematical Society Colloquium Publications 44 (1998).
\bibitem[M]{Milne}
J.~S.~Milne,
\href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{\emph{Abelian Varieties}},
course notes, \S10.
\bibitem[PVZ]{PVZ}
S.~Patrikis, J.~F.~Voloch and Y.~G.~Zarhin,
\arx{1506.04379}{Anabelian geometry and descent obstructions on moduli spaces},
arXiv:1506.04379.
\bibitem[T]{Totaro}
B.~Totaro,
\arx{1402.3666}{Hodge structures of type $(n,0,\ldots,0,n)$},
arXiv:1402.3666 (2014).
\end{thebibliography}
\endgroup
\end{document}